\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Fourier localization on Bohr sets in finite abelian groups},
  pdfsubject={A local inverse theorem from a single higher autocorrelation moment}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\T}{\mathbb T}
\newcommand{\spn}{\operatorname{Span}_{\pm}}
\newcommand{\HH}{\mathsf H}
\newcommand{\II}{\mathsf I}
\newcommand{\KL}{\operatorname{D}_{\mathrm{KL}}}
\newcommand{\law}{\mathcal L}
\newcommand{\one}{\mathbf 1}
\newcommand{\wh}{\widehat}
\DeclareMathOperator{\supp}{supp}
\title[Bohr sets in finite abelian groups]{Fourier localization on Bohr sets\\
in finite abelian groups}
\author{James Leng}
\begin{document}
\maketitle

\begin{abstract}
In previous work, Mili\'cevi\'c and the author established an inverse theorem for the Kelley-Meka $U^{2, r}$ norm for functions on $\mathbb{F}_2^n$. The purpose of this note is prove such an inverse theorem that holds over any finite abelian group. This proof was found by ChatGPT 6.2-Astra on max reasoning.
\end{abstract}

\section{Introduction}
Let $G$ be a finite abelian group. Write $\T=\mathbb R/\mathbb Z$ and $\wh G=\operatorname{Hom}(G,\T)$
additively. For $\xi\in\wh G$ put $\chi_\xi(x)=\exp(2\pi i\,\xi(x))$.
For $f\colon G\to\mathbb C$, set
\[
 \wh f(\xi)=\E_x f(x)\overline{\chi_\xi(x)},\qquad
 F(h)=(f\circ f)(h)=\E_x f(x+h)\overline{f(x)}.
\]
With the absolute-moment convention, $\|f\|_{U^{2,r}}^2=\|F\|_{L^r(G)}$.
For real $F$ and odd integer $r$, the hypothesis $\E F^r\ge\varepsilon^{2r}$
also implies $\|F\|_r\ge\varepsilon^2$.

In \cite{LM}, Mili\'cevi\'c and the author and considered an inverse theorem for the $U^{2, r}(\mathbb{F}_2^n)$ norm. In it they showed the following.
\begin{theorem}\label{inversetheoremu2rStrong}
    Let $G = \mathbb{F}_2^n$. Suppose that a function $f : G \to \mathbb{R}$ satisfies $\|f\|_{U^{2,r}(G)} \geq \varepsilon$ and $\|f\|_{L^2} \leq K$ for some $\varepsilon > 0$ and $K \geq 1$. Then one of the following holds.
    \begin{itemize}
        \item[(i)]  We have $\|f\|_{U^{2,s}(G)} \geq 3$ for some $s \leq O(r^2 \log(\varepsilon^{-1} K))$.
        \item[(ii)] There exists a subspace $V \leq G$ of codimension $O(r^2 \log(\varepsilon^{-1} K))$ such that
        \[\mathbb{E}_{x \in V} |f \circ f(x)|^2 \geq \exp(-r \log r / \exp(\sqrt{\log r}))\,\, (\varepsilon /K)^{O(r/\log \log r)}.\]
    \end{itemize}
\end{theorem}
The purpose of this article is to prove a result which holds for more general finite abelian groups. Before we state the result, we require a few definitions. For a list $\Gamma=(\gamma_1,\ldots,\gamma_k)$ in $\wh G$ and
widths $w_j>0$, write
\[
 B(\Gamma,w)=\{x\in G:\|\gamma_j(x)\|_{\T}\le w_j
          \text{ for }1\le j\le k\},\qquad
 \spn(\Gamma)=\Big\{\sum_{j=1}^k c_j\gamma_j:c_j\in\{-1,0,1\}\Big\}.
\]
Here $\|z\|_{\T}$ is the distance to the nearest integer. A scalar
width is used at every frequency. The rank is at most the length of the
list, which may contain repetitions. A list is \emph{dissociated} if
only the all-zero choice of coefficients gives a zero signed sum.
\begin{theorem}\label{thm:main}
Let $G$ be a finite abelian group. Suppose $r\ge4$, $\|f\|_2=1$, and $\|f \circ f\|_r\ge\varepsilon^2$ for
$0<\varepsilon\le1$. Put $D=\log(1/\varepsilon)$ and $L=\log(2r)$.
For absolute constants $c,C>0$, set
\begin{equation}\label{eq:parameters}
 u=\exp\!\big[-C(1+D\sqrt r\,L^{1/4})\big].
\end{equation}
There is an integer $1\le d\le C(1+rD)^2$ for which both conclusions hold.
\begin{enumerate}
\item There is a common-radius Bohr set $B=B(\Gamma,1/(10d))$ of
rank at most $d$ such that
\begin{equation}\label{eq:translate}
 \frac{|B|}{|G|}\ge(10d)^{-d},\qquad
 \E_t\left|\E_{b\in B}f(t+b)\right|^2\ge c u .
\end{equation}
In particular, some translate has a mean of magnitude at least $\sqrt{cu}$.
\item There is a centered Bohr set $B_0=B(\Gamma_0,w)$ of rank at most
$d$, with frequency-dependent widths, for which
\begin{equation}\label{eq:center}
 \min_j w_j\ge\frac{cu}{d^2},\qquad
 \E_{h\in B_0}|(f\circ f)(h)|^2\ge c u .
\end{equation}
\end{enumerate}
In particular, at fixed $r$ the rank is
$O_r(1+\log^2(1/\varepsilon))$ uniformly over all finite abelian groups.
\end{theorem}
\begin{remark}
Note that this does not follow from the $U^2(G)$ inverse theorem. This is because we have
\[
 \|\wh f\|_\infty^2\ge\sum_\xi|\wh f(\xi)|^4
   =\|f\|_{U^2}^4=\E_G |F|^2\ge\E_G|F|^r\ge\varepsilon^{2r}.
\]
Note that this gives a correlation of $\varepsilon^{r}$, while the correlation for Theorem~\ref{eq:parameters} is $\varepsilon^{o(r)}$. 
\end{remark}

\subsection{AI use and methodology}
After the authors completed \cite{LM}, the first author prompted ChatGPT 6.2-Astra on max setting with the following message:

``Try for 3 hours to improve the quantitative bounds for Theorem 4. I'd be especially interested if you could prove a version of Theorem 2 for $\mathbb{Z}_N$ with $N$ prime (with subspaces replaced with Bohr sets)."\footnote{Here, Theorems 2 and 4 refers to \cite[Theorem 2, Theorem 4]{LM}.}

The first author then attached the manuscript \cite{LM}. After 3 hours and 22 seconds of thought, ChatGPT returned a document giving a modest improvement to \cite[Theorem 4]{LM}\footnote{Since the improvement was modest and details extremely technical, we decided not to include it here.} and claimed a solution to \cite[Theorem 2]{LM} that holds for the group $\mathbb{Z}_N$. A few prompts later, the first author asked ChatGPT to generalize the argument to all finite abelian groups, explicitly asking ``Can you generalize this to all finite abelian groups?". It subsequently produced the argument in this document.

The following proof is presented with very minimal editing. We have decided to release the manuscript as ``raw data" in the form of a baseline for what is possible for this problem with the use of AI.
\section{From a signed span to a Bohr set}\label{sec:fourier}
Define probability masses on the dual group by
\[
 \mu(\xi)=|\wh f(\xi)|^2,\qquad
 \widetilde\mu(\xi)=\mu(-\xi),\qquad
 \lambda=\mu*\widetilde\mu ,
\]
where $*$ is counting convolution on $\wh G$. Fourier inversion and
$\chi_\xi\overline{\chi_\eta}=\chi_{\xi-\eta}$ give
\[
 F(x)=\sum_{\xi\in\wh G}\mu(\xi)\chi_\xi(x),\qquad
 |F(x)|^2=\sum_{\xi\in\wh G}\lambda(\xi)\chi_\xi(x).
\]

\begin{proposition}[Spectral estimate]\label{prop:span}
Under the hypotheses of Theorem~\ref{thm:main}, a list $\Lambda$ of
length $O((1+rD)^2)$ satisfies $\lambda(\spn(\Lambda))\ge u$,
with $u$ as in \eqref{eq:parameters}.
\end{proposition}
Appendix~\ref{app:entropy} proves the proposition by conditioning sums of
independent increments in $\wh G$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Write $\Sigma=\spn(\Lambda)$, $k=|\Lambda|$, and $d=k+1$, adjoining
a zero generator first if the list is empty. Set $\rho=1/(10d)$.

\smallskip\noindent\emph{A translate with a large mean.}
The identity
\[
  \lambda(\Sigma)=\sum_\eta\mu(\eta)\mu(\eta+\Sigma)
\]
gives a frequency $\eta$ with $\mu(\eta+\Sigma)\ge u$. Form
$B=B((\Lambda,\eta),\rho)$. If $\xi=\eta+\sum_j c_j\gamma_j\in\eta+\Sigma$
and $b\in B$, additivity into $\T$ gives
\[
 \|\xi(b)\|_{\T}\le\|\eta(b)\|_{\T}+\sum_j |c_j|\,\|\gamma_j(b)\|_{\T}
       \le d\rho=1/10 .
\]
Consequently $\Re\E_{b\in B}\chi_\xi(b)\ge\cos(\pi/5)$.
Parseval in the translate parameter $t$ now gives
\begin{equation}\label{eq:parseval}
 \E_t\left|\E_{b\in B}f(t+b)\right|^2
 =\sum_\xi\mu(\xi)\left|\E_{b\in B}\chi_\xi(b)\right|^2
 \ge\cos^2(\pi/5)\,\mu(\eta+\Sigma).
\end{equation}
Map $G$ to $\T^d$ by evaluating its $d$ chosen characters and partition
each circle into $10d$ equal arcs. The preimage of one product cell has
at least $|G|/(10d)^d$ elements. Subtract one fixed element of this preimage
from all its elements to obtain as many distinct elements of $B$.
For variable widths the same argument gives the density bound
$|B(\Gamma,w)|/|G|\ge\prod_j\lceil 1/w_j\rceil^{-1}$.

\smallskip\noindent\emph{The centered autocorrelation average.}
Write $\Lambda=(\gamma_1,\ldots,\gamma_k)$ and put
\[
 K(x)=\prod_{j=1}^k\left(1-\frac{\|\gamma_j(x)\|_{\T}}{\rho}\right)_+,
 \qquad \beta(x)=\frac{K(x)}{\E_G K}.
\]
On $\T$ the tent is the autocorrelation of an interval $I$ of length
$\rho$, divided by $\rho$. Its Fourier coefficients
$a_n=|\wh{\one_I}(n)|^2/\rho$ are nonnegative and sum to one.
After composition with any $\gamma\in\wh G$, the coefficient at $\xi$
is $\sum_{n:\,n\gamma=\xi}a_n$. Hence each factor has nonnegative
Fourier coefficients, as does their product. On the support of $\beta$,
$\|\xi(x)\|_{\T}\le k\rho\le1/10$ for $\xi\in\Sigma$.
Since $\beta$ is even with mean one, $\wh\beta(\xi)\ge\cos(\pi/5)$
on $\Sigma$. Thus
\begin{equation}\label{eq:tent}
 \E_x\beta(x)|F(x)|^2
   =\sum_\xi\lambda(\xi)\wh\beta(-\xi)
   \ge \cos(\pi/5)\,\lambda(\Sigma)\ge 3u/4 .
\end{equation}
Choose the $W_j$ independently and uniformly on $[0,\rho]$. Then
$\E_W\one_{B(\Lambda,W)}(x)=K(x)$. Weight this law of $W$ by
$|B(\Lambda,W)|$ and normalize. Under the new law the expectation
of $\E_{B(\Lambda,W)}|F|^2$ is the left side of \eqref{eq:tent}.
Conditioned on the other coordinates, the new density in $W_j$ is
nondecreasing, since the box size is nondecreasing. Hence
$\Prob(W_j<s)\le s/\rho$ under the new law. The probability that any
width is below $\rho u/(4d)$ is at most $u/4$. As $|F|^2\le1$,
the contribution from the remaining boxes to the mean is at least
$u/2$. One of them gives \eqref{eq:center}, with all widths at least
$u/(40d^2)$.
\end{proof}
\section{Subgroups and the elementary Fourier bound}
\begin{corollary}[A common subgroup]\label{cor:subgroup}
Under the hypotheses of Theorem~\ref{thm:main}, let $m$ be the exponent of
$G$, and let $d,u$ be as in the theorem. There is a subgroup $H\le G$ with
\[
 [G:H]\le m^d,\qquad
 \E_t\left|\E_{h\in H}f(t+h)\right|^2\ge u,\qquad
 \E_{h\in H}|F(h)|^2\ge u .
\]
For $G=\mathbb F_p^n$, one can take a subspace of codimension at most $d$.
\end{corollary}
\begin{proof}
Use $\Gamma=(\Lambda,\eta)$ from the proof of Theorem~\ref{thm:main} and
take $H=\bigcap_{\gamma\in\Gamma}\ker\gamma$. Evaluation of $\Gamma$
embeds $G/H$ in $(\tfrac1m\mathbb Z/\mathbb Z)^d$, so $[G:H]\le m^d$.
In particular, $H=B(\Gamma,1/(2m))$.
The annihilator $H^\perp=\{\xi\in\wh G:\xi|_H=0\}$ contains both
$\Sigma$ and $\eta+\Sigma$. Orthogonality on $H$ identifies the first
average with $\mu(H^\perp)\ge\mu(\eta+\Sigma)$ and the second with
$\lambda(H^\perp)\ge\lambda(\Sigma)$.
\end{proof}

\subsection*{A local mean of size \texorpdfstring{$\varepsilon/2$}{epsilon/2}}
Suppose $r\ge2$, $\|f\|_2=1$, and $\|F\|_r\ge\varepsilon^2$.
Sampling the Fourier spectrum gives a list $\Gamma$ of at most $d$
frequencies such that
\begin{equation}\label{eq:rudin}
 d\ll r\varepsilon^{-4},\qquad
 \rho=\frac{1}{10d},\qquad
 \E_t\left|\E_{b\in B(\Gamma,\rho)} f(t+b)\right|^2
       \ge\varepsilon^2/4 .
\end{equation}
Indeed, sample $d$ frequencies independently from $\mu$. Scan them in
order and retain a frequency whenever it lies outside the signed span
of all previous retained frequencies. The retained list is dissociated.
Rudin's inequality bounds the $L^r$ norm of its character sum by
$C\sqrt{rd}$, as proved below. The character sum of the full sample
has expectation $dF$. If $v_d$ is the largest $\mu$-mass of a signed span
on at most $d$ generators, each draw is discarded with conditional
probability at most $v_d$. The triangle inequality gives
$d\|F\|_r\le C\sqrt{rd}+dv_d$. Taking
$d=\lceil 4C^2r\varepsilon^{-4}\rceil$ gives $v_d\ge\varepsilon^2/2$.
Use a maximizing span in \eqref{eq:parseval}, padding its list with
zeros if needed and taking center $0$,
and use $\cos^2(\pi/5)>1/2$. Some translate therefore has a mean
of magnitude at least $\varepsilon/2$.

This span also controls the centered autocorrelation. For the associated
tent $\beta$ from Section~\ref{sec:fourier}, Fourier inversion gives
$\E\beta\Re F=\sum_\xi\mu(\xi)\wh\beta(\xi)
\ge\cos(\pi/5)\varepsilon^2/2$. In the random-width argument discard
boxes having a width below $\rho\varepsilon^2/(8d)$. Their total
probability is at most $\varepsilon^2/8$, and $\Re F\le1$, so one
remaining box has $\E_{B_0}\Re F\gg\varepsilon^2$. In particular,
\[
 \operatorname{rank}B_0\le d,\qquad
 \min_j w_j\gg\varepsilon^2/d^2,\qquad
 \E_{B_0}|F|^2\ge|\E_{B_0}F|^2\gg\varepsilon^4 .
\]

For the character-sum estimate, whose cyclic form is recorded in
\cite[Lemma 3]{SS}, take $k\ge1$ dissociated frequencies and write
$S(x)=\sum_{j=1}^k\chi_{\gamma_j}(x)$. For $|\omega|=1$ and $0\le t\le1/2$,
the inequality $e^s\le(1+s)e^{s^2}$ for $|s|\le1/2$ gives
\[
 \E_x e^{t\Re(\omega S(x))}
 \le e^{kt^2}\E_x\prod_{j=1}^k
         \big(1+t\Re(\omega\chi_{\gamma_j}(x))\big)=e^{kt^2}.
\]
Every nonconstant term in the expanded product has mean zero by
dissociation. Apply the exponential bound with
$\omega\in\{1,-1,i,-i\}$ and $t=v/(2\sqrt2\,k)$ to get
$\Prob(|S|\ge v)\le4e^{-v^2/(8k)}$ for $0\le v\le k$.
As $|S|\le k$, integrating this tail gives $\|S\|_r\ll\sqrt{rk}$.
\appendix
\section{Proof of the spectral estimate}\label{app:entropy}
The increments take values in $\wh G$. We write $P^{*n}$ for $n$-fold
convolution and use natural logarithms for entropy $\HH$, mutual
information $\II$, and relative entropy $\KL$.

\begin{lemma}[Conditional copies]\label{lem:copies}
For jointly distributed $Y,Z$ in a finite abelian group, set
$P_z=\law(Y\mid Z=z)$. For a power of two $q\ge2$,
\[
 \E_z\HH(P_z^{*q})\le \HH(Z)+q\big(\HH(Y+Z)-\HH(Z)\big)
                  +q\log_2(q)\,\II(Y;Z).
\]
\end{lemma}
\begin{proof}
We follow Leng and Mili\'cevi\'c \cite[\S6]{LM}. Let $A,B$ be
independent given $Z$, set $T=A+B+Z$ and put $g(A)=\HH(A+Z)-\HH(Z)$.
By submodularity, $\HH(T)+\HH(A,B,Z)\le\HH(A,T)+\HH(B,T)$.
Bounding $\HH(A,T)$ by $\HH(A)+\HH(B+Z)$ and interchanging $A,B$
in the other term gives
\[
 g(A+B)\le g(A)+g(B)+\II(A;Z)+\II(B;Z).
\]
Given $Z$, let $S_t$ be the sum of $t$ independent draws from $P_Z$.
Conditional independence and data processing give $\II(S_t;Z)\le t\II(Y;Z)$.
Applying the inequality to two such blocks, independent given $Z$, gives
$g(S_{2t})/(2t)\le g(S_t)/t+\II(Y;Z)$. Iterate from $1$ to $q$ and
use $\E_z\HH(P_z^{*q})=\HH(S_q\mid Z)\le\HH(Z+S_q)$.
\end{proof}

\begin{lemma}[Conditioning on a return]\label{lem:return}
With $\lambda,r,D,L$ as in Proposition~\ref{prop:span},
there are a power of two $q\asymp r/\sqrt L$ and a law $P$ supported
on $\supp\lambda$ such that
\begin{equation}\label{eq:return}
 \KL(P\Vert\lambda)\ll D,\qquad \HH(P^{*q})\ll rD .
\end{equation}
\end{lemma}
\begin{proof}
Put $m=\lceil r/2\rceil$. In the expansion of $|F|^{2m}$, orthogonality
on $G$ selects the $m$-tuples of frequencies with sum zero in $\wh G$. Hence
\[
 p_0=\lambda^{*m}(0)=\E|F|^{2m}\ge\varepsilon^{4m},
 \qquad D_*=\frac1m\log(1/p_0)\le4D .
\]
Choose dyadic $q\ge2$ comparable to $m/\sqrt{\log(2m)}$. For bounded $m$
or $p_0=1$, take $P=\delta_0$. Indeed, Cauchy--Schwarz gives
$\|\lambda\|_\infty=\lambda(0)$, so $p_0\le\lambda(0)$ and
$\KL(\delta_0\Vert\lambda)\le mD_*$.

Condition $m$ independent $\lambda$-increments on having sum zero.
Write $X_{[j]}=(X_1,\ldots,X_j)$ for the first $j$ conditioned increments,
and $Q$ for their common marginal. The divergence of the conditioned law
from $\lambda^{\otimes m}$ is $mD_*$, so the chain rule gives
\[
 \sum_j\HH(X_j)-\HH(X_{[m]})+m\KL(Q\Vert\lambda)=mD_* .
\]
Each block sum is determined by the block and also by its complement.
Its entropy is bounded by the mutual information across this cut, hence by $mD_*$.

Let $a_j=\E\KL(\law(X_{j+1}\mid X_{[j]})\Vert\lambda)$
for $0\le j<m$. Then $\sum_j a_j=mD_*$.
Exchangeability and conditioning make $\HH(X_{j+1}\mid X_{[j]})$
nonincreasing in $j$, so the $a_j$ are nondecreasing.
In particular $a_j\le4D_*$ for $j\le3m/4$.
Put $T=\lfloor m/(8\sqrt{\log(2m)})\rfloor$. Summing
$a_{s+T}-a_s$ over $\lceil m/4\rceil\le s\le\lfloor m/2\rfloor$
leaves at most $T$ positive end terms. Choose an $s$ for which
$a_{s+T}-a_s\ll TD_*/m$.

Set $W=X_{[s]}$ and $Z_t=\sum_{j=1}^t X_{s+j}$, with $Z_0=0$.
The block entropy bound gives $\HH(Z_t\mid W)\le mD_*$.
Telescoping up to $T$ gives some $1\le t\le T$ such that, with
$Y=X_{s+t}$ and $Z=Z_{t-1}$,
\[
 \HH(Y+Z\mid W)-\HH(Z\mid W)\le mD_*/T,\qquad
 \II(Y;Z\mid W)\le a_{s+t-1}-a_s\ll TD_*/m .
\]
The information bound follows by revealing all intervening increments.
For $P=\law(Y\mid W,Z)$ convexity gives $\E\KL(P\Vert\lambda)\le a_{s+t-1}
\le4D_*$. Lemma~\ref{lem:copies}, applied conditionally on $W$, gives
\[
 \E\HH(P^{*q})\le mD_*+q\,mD_*/T+O\big(q\log(2q)\,TD_*/m\big)\ll mD_* .
\]
Here $T\asymp q\asymp m/\sqrt{\log(2m)}$. Markov's inequality gives
a realization of $P$ satisfying both bounds in \eqref{eq:return}.
\end{proof}

\begin{lemma}[Extracting a signed span]\label{lem:extract}
Let $\lambda$ be a probability mass on a finite abelian group. Given
a law $P$ supported on $\supp\lambda$ and an integer $q\ge2$, write
\[
 J=q^{-1}\HH(P^{*q})+q^{-1/2}\KL(P\Vert\lambda).
\]
A signed span on $O((1+qJ)^2)$ generators has $\lambda$-mass
at least $\exp[-O(1+\sqrt q\,J)]$.
\end{lemma}
\begin{proof}
For a distribution $\mathcal F$ on laws supported on $\supp\lambda$,
draw independent $P_i\sim\mathcal F$ and put $h_j=\E\HH(P_1*\cdots*P_j)$,
$h_0=0$, $k=\E\KL(P_1\Vert\lambda)$. Minimize $h_q/q+k/\sqrt q$
over $\mathcal F$. The objective is continuous on the weakly compact
space of probability measures on the simplex. The competitor concentrated
at $P$ gives $h_q\le qJ$ and $k\le\sqrt q\,J$ at the minimum.

For $n\ge1$, draw $P_1,\ldots,P_n$ from the minimizer, then draw
$A_i\sim P_i$ independently given the laws. Let the new family consist
of the posteriors of $A_1$ given the laws and the row sum $S=\sum_i A_i$.
Its mean divergence increases by $\II(A_1;S\mid P_1,\ldots,P_n)=h_n-h_{n-1}$,
since the mean cross-entropy against $\lambda$ is preserved.

\begin{samepage}
Take $q$ independent rows. The new $q$-fold entropy is the entropy
of the first column sum given all indices and all row sums. Keeping
only the indices and the grand total bounds this entropy above by
$h_q+h_{q(n-1)}-h_{qn}$, because the first column sum and the sum
of the remaining columns are independent given the indices.
Minimality of the old family yields
\[
 h_{qn}-h_{q(n-1)}\le\sqrt q\,(h_n-h_{n-1}).
\]
\end{samepage}
Summing in $n$ gives $h_{qn}\le\sqrt q\,h_n$. Independent addition
makes $h_n$ nondecreasing. For $q^{j-1}<n\le q^j$, iteration from
$h_q\le qJ$ gives $h_n\le qJ\,q^{(j-1)/2}\le qJ\sqrt n$.
This bound also holds at $n=1$.

Put $\nu=\E_{R\sim\mathcal F}(R*\widetilde R)$ and
$n=\max(1,\lceil(8qJ/\log2)^2\rceil)$. From each of $n$ independent
indexed laws draw two independent elements $A_i,A'_i$. Choose one per
pair by independent fair coins. Their sum has conditional entropy $h_n$
given the indices. Given the pairs as well, this sum is a translate of
a sum of independent Bernoulli multiples of $A_i-A'_i$. If $j$
differences are dissociated, their $2^j$ subset sums are distinct.
They contribute $j\log2$ entropy, and independent addition can only
increase it.

The differences are independent with law $\nu$. Scan them and keep
each difference outside the signed span of the previously kept ones.
The result is dissociated. If $v$ is the largest $\nu$-mass of a
signed span on at most $n$ generators, each difference is kept with
conditional probability at least $1-v$. Hence
$n(1-v)\log2\le h_n\le qJ\sqrt n$ and $v\ge7/8$.
Let $\Sigma_0$ attain this mass. Markov's inequality gives one indexed
law $R$ with
\[
 (R*\widetilde R)(\Sigma_0)\ge1/2,\qquad
 \KL(R\Vert\lambda)\le 4\sqrt q\,J .
\]
Indeed each failure has probability at most $1/4$. Some translate
$A=z+\Sigma_0$ then has $R(A)\ge1/2$. Relative entropy applied to
the event $A$ gives
$\KL(R\Vert\lambda)\ge R(A)\log(1/\lambda(A))-\log2$.
Adjoin $z$ to the generator list of $\Sigma_0$ to get a signed span
containing $A$, of the asserted mass and rank.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:span}]
Take $P,q$ from Lemma~\ref{lem:return}. Since $q\asymp r/\sqrt L$,
Lemma~\ref{lem:extract} gives the claimed rank and mass upon substituting
\[
 qJ=\HH(P^{*q})+\sqrt q\,\KL(P\Vert\lambda)\ll rD,\qquad
 \sqrt q\,J=\frac{\HH(P^{*q})}{\sqrt q}+\KL(P\Vert\lambda)
          \ll D\sqrt r\,L^{1/4}. \qedhere
\]
\end{proof}

\end{document}